\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksnumbered=true,bookmarksdepth=2,
 pdftitle={Tsuboi's one-leaf map in codimension two: rational null-homotopy and integral obstructions},
 pdfauthor={Nuutti Kuosa},
 pdfkeywords={Haefliger structure, germ, foliation, Postnikov section, rational homotopy}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Hom}{\operatorname{Hom}}
\allowdisplaybreaks[2]
\title{\vspace{-2em}\bfseries\LARGE Tsuboi's one-leaf map in codimension two\\[5pt]
\Large Rational null-homotopy and integral obstructions}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{}
\begin{document}
\maketitle
\vspace{-1.8em}
\begin{abstract}
We prove that the universal one-leaf map for smooth framed
Haefliger structures of codimension two is null-homotopic after
rationalization of the target. This holds on the entire source
with arbitrary holonomy. The proof compares the block and
symmetric square representations over number fields. Their
framed evaluations are homotopic, whereas on the surviving
degree-three generators their pullbacks differ by a factor of four.

Integrally the map is null through the fifth Postnikov stage.
For a choice of this null-homotopy the sixth obstruction comes
from a divisible torsion subgroup of the sixth homotopy group.
The map on seventh homology vanishes for all constant coefficients. At every odd prime,
vanishing on sixth homology is equivalent to nullity through the
seventh stage on all finite tests. The unrestricted integral
question remains open.
\end{abstract}

\section{Motivation and the one-leaf question}

What can a foliation tell us when we restrict it to a single
leaf? A loop in the leaf acts on a small transverse disc by a
germ fixing its centre. These holonomy germs determine the
Haefliger structure on the leaf. Even a trivial normal bundle
allows nontrivial holonomy. For example, the suspension of
$(x,y)\mapsto(2x,y/2)$ has a circular leaf with a trivial normal
plane bundle and a return map of infinite order.

In 1984 Tsuboi asked whether the restricted structure is
homotopically trivial when the normal bundle is trivial. He
proved the codimension-one case
\cite[pp.~222--223, Theorem~1.1]{Tsuboi}. We consider the smooth
framed question in the September 2025 revision of the CIRM
problem list by Nariman and Yazdi \cite[Question~9.3, p.~33]{List}. Start with a
foliation near the zero section of a trivial vector bundle,
transverse to the fibres, with the zero section itself a leaf.
Can the resulting structure be deformed to the trivial one
through framed Haefliger structures? The zero section need
only be a leaf at the start of the deformation.

\paragraph{Why a framing matters.}
The March 2025 version \cite[Question~9.3, p.~33]{ListFirst}
asked about oriented structures. For $q\ge2$ let the generator
of $\ZZ/2$ act by a half-turn in a coordinate plane and fix its
complement. Over $B(\ZZ/2)$ the normal bundle is the sum of
two sign lines and a trivial bundle. Its second Stiefel--Whitney
class is $x^2\ne0$, where $x$ generates
$H^1(B(\ZZ/2);\mathbb F_2)$. This already rules out a
null-homotopy in the oriented formulation. A framing excludes
this example. In codimension one the positive linear group is
contractible, so the two formulations agree.

A related distinction arises in Ghys's Problem~F.1.1 in
Langevin's list from the 1992 Rio meeting \cite{Langevin}.
Monod and Nariman proved that the universal Euler class of
flat oriented topological $S^3$-bundles is unbounded
\cite[Theorem~1.8]{MN}. Even on a single closed oriented
four-manifold the Euler numbers can be unbounded
\cite[\S4]{FixedBase}. Here the framing trivializes the normal
bundle. The Euler class that enters our proof lives on the base
of a circle bundle of frames and pulls back to zero on its
total space.

\subsection*{The universal map}

Let $\Gamma_q^+$ be the \'etale groupoid of germs of
orientation-preserving smooth local diffeomorphisms of $\RR^q$,
$G_q^0$ its discrete isotropy group at zero, and $L_q=\GL_q^+(\RR)$
with its Lie group topology. Derivatives define the horizontal
maps to $BL_q$ in the diagram of homotopy fibres
\[
\begin{array}{ccccc}
\mathcal X_q&\longrightarrow&BG_q^0&\longrightarrow&BL_q\\
{\scriptstyle j_q}\downarrow&&\downarrow&&\Vert\\
\mathcal F_q&\longrightarrow&B\Gamma_q^+&\longrightarrow&BL_q .
\end{array}
\]
The question asks whether $j_q$ is null-homotopic. Taking positive
germs gives the same fibres as taking all germs. Pull back along
the orientation cover of the linear classifying space. In the
resulting groupoid the positive objects form an equivalent full
subgroupoid, since reflection interchanges the orientations.
The same argument applies at the fixed point.

The Hurder--Vogt question, Problem~F.2.1 in \cite{Langevin}
and Question~9.2 in \cite{List}, is the special case of trivial
holonomy. It asks about the restriction of $j_q$ to the frame
fibre $L_q$. In codimension two this fibre has the homotopy
type of a circle, so simple connectivity of $\mathcal F_2$
settles that restriction. It also settles the circular example
above, whatever the return map. The full question asks for one
null-homotopy that works for all holonomy and in every
dimension. Even the $2q$-connectivity bound of the smooth
Haefliger--Thurston conjecture would give only
$4$-connectivity in this case.

We know of no general integral answer in smooth codimension
$q\ge2$. For $q=2$ we prove that a single null-homotopy exists
after rationalizing the target. The integral problem already
has a specific difficulty in degree six. A nonzero image on
sixth integral homology would give a counterexample, yet
every reduction modulo an integer misses this image. Theorems
\ref{th:lift}--\ref{th:criterion} explain the role of divisible
torsion and the extent to which this one homology map controls
finite tests.

\subsection{Results}

Use CW models, with fat realization for the nerves below.
Write $P_n$ for the $n$th Postnikov section, $Y_{\QQ}$ for
rationalization and $Y_{(p)}$ for localization at a prime $p$.
We will localize simply connected targets only. Put $F=\mathcal F_2$.
We use classical $(q+1)$-connectivity of $\mathcal F_q$ in
the smooth category \cite[Theorem~3.3]{Hurder}.

For a subfield $L\subseteq\RR$ set
\[
 B_n(L)=B(\SL_n(L)^\delta),\qquad
 X_n(L)=E\SL_n(L)^\delta\times_{\SL_n(L)^\delta}\SL_n(\RR).
\]
Here $\delta$ means the discrete topology and the action on the
Lie group is by left translation. Write $X=X_2(\RR)$ and let
$f:X\to F$ be induced by linear germs at the origin with the
specified frames. We distinguish $X$ from the full source
$\mathcal X_2$. A finite test of a map means precomposition
with a map from a finite CW complex.

\begin{theorem}\label{th:rat}
Both $f:X\to F$ and $j_2:\mathcal X_2\to F$ become
null-homotopic on composition with $F\to F_{\QQ}$.
\end{theorem}

The conclusion is a single null-homotopy on each whole source.
In particular there is no restriction on the dimension of the
test or on the field generated by the holonomy. Write
$E=F\langle5\rangle$ for the homotopy fibre of $F\to P_5 F$.

\begin{theorem}\label{th:lift}
Stabilization $s:\mathcal F_1\to F$ and $j_2$ are null through
$P_5F$. There is a lift $\widetilde j:\mathcal X_2\to E$ of $j_2$
whose first class
\[
                 o_6\in H^6(\mathcal X_2;\pi_6 F)
\]
comes from coefficients in a divisible torsion subgroup of
$\pi_6 F$. For every CW test $T$ the class of this lift in the
abelian group $[T,P_7E]$ belongs to a divisible subgroup.
For finite $T$ it belongs to a divisible torsion subgroup.
\end{theorem}

The group law here comes from stabilization of the highly
connected cover. The assertion about $o_6$ specifies coefficients.
On an infinite source a class with torsion coefficients need
not itself have finite order.

\begin{theorem}\label{th:hom}
For every abelian group $M$ the homomorphism
\[
            (j_2)_*:H_7(\mathcal X_2;M)\longrightarrow H_7(F;M)
\]
is zero. If $M$ is torsion, the induced map on reduced homology
vanishes in every degree through seven. In degree six and for
arbitrary $M$ the image in $H_6(F;M)$ equals the image of
\[
   H_6(\mathcal X_2;\ZZ)\otimes M \xrightarrow{(j_2)_*\otimes 1}
   H_6(F;\ZZ)\otimes M\longrightarrow H_6(F;M).
\]
\end{theorem}

\begin{theorem}\label{th:criterion}
If $H_6(F;\ZZ)$ contains no Pr\"ufer $p$-group, $j_2$ is null
in $P_6(F_{(p)})$ on the whole source and in $P_7(F_{(p)})$ on
every finite test. In particular every finite test of dimension
at most seven is null in $F_{(p)}$ under this hypothesis.

For any odd prime $p$, the following conditions are equivalent.
\begin{enumerate}
\item Every finite test of $j_2$ is null in $P_7(F_{(p)})$.
\item Every finite test of dimension at most six is null in
      $P_6(F_{(p)})$.
\item The map $(j_2)_*$ on sixth homology with coefficients
      in $\ZZ_{(p)}$ is zero.
\end{enumerate}
At $p=2$, condition \textup{(3)} implies that four kills the
class in $[T,(P_7E)_{(2)}]$ of the lift from Theorem~\ref{th:lift} on finite
tests factoring through $X_2(\overline{\QQ}\cap\RR)$ by linear
germs with their frames.
\end{theorem}

\subsection{Method and relation to earlier work}

The frame-orbit results in \cite{Orbit,Proj,Rotation} concern
the case of trivial holonomy. The companion manuscript
\cite[\S\S2--3]{Trace} treats restricted projective traces and
develops the sphere comparison, finite specialization and a stable
factorization for algebraic holonomy. Combining those ingredients also gives
the integral homology conclusion in degree seven. Here we prove
the coefficient version as a consequence of the factorization.
The new steps relative to \cite{Trace} are the all-degree
rational calculation, the integral lifts on the whole real
source and the reduction to sixth homology on finite tests. We give proofs here so that no result from that
manuscript is needed. For a different regularity and a torus
source, Jekel \cite{Jekel} studied the distinction between
one-leaf homology and homotopy.

Section~\ref{sec:geometry} reduces the map to two evaluations of
sphere actions. Section~\ref{sec:arith} computes their pullbacks
by Borel--Yang and a calculation on the frame fibres.
Section~\ref{sec:ratglobal} uses their different weights to
annihilate all rational obstruction classes and treats the
passage to the infinite source. The integral argument in
Section~\ref{sec:int} starts instead with a lift of the transverse
product on both axes. A quotient of third homology suffices to
factor the lift through a rational spectrum in degrees six and
seven. Section~\ref{sec:tests} then isolates the role of sixth
homology.

\section{Framed homotopies}\label{sec:geometry}

We first give constructions on the full classifying spaces. Only the
specialization at the end of the section requires a finite test.

\subsection{Moving a marked point}

We use numerable Haefliger cocycles \cite{Haefliger}. Over a CW complex
$B$, write $x_i(b)$ for the marked point of chart $i$ and $M_i(b)$ for
its positive frame. The transition germ $g_{ji}$ carries $x_i$ to $x_j$
and satisfies $D_{x_i}g_{ji}M_i=M_j$. The topology on germs has basic
open sets consisting of the germs of one fixed local diffeomorphism at
the points of an open subset of its domain. In particular a transition
can be represented locally on the base by a fixed map, even when
$x_i$ varies. We also use this description in oriented manifold charts.

For clarity, the groupoid of framed points has objects $(x,M)$ and
arrows given by such germs with their source frame. Its classifying
space models $\mathcal F_q$. Indeed its nerve is the degreewise
pullback of the nerve of the translation groupoid of $\GL_q^+(\RR)$
acting on itself along the derivative functor. In each degree the
projection to the germ nerve is a product projection with the initial
frame as extra coordinate. Face maps transport this coordinate by
isomorphisms. The realization criterion for homotopy cartesian
semi-simplicial maps \cite[Theorem~2.12]{GERW}, applied to the two
projections, identifies their homotopy fibres over vertices with
the initial frame spaces. The comparison is the identity on these
fibres and every point lies in the path component of a vertex.
This gives a homotopy pullback on fat realizations. The translation
groupoid has contractible realization.

A locally finite partition of unity subordinate to the charts gives
the classifying map by taking the active indices in a fixed order,
with the weights as barycentric coordinates. A change of charts
induces a homotopy by using both sets of charts with the cross
transitions and weights scaled by $1-t$ and $t$. At each point one
may keep all the indices whose closed supports contain it, using the
face identifications for weights that vanish. Thus framed cocycles
on $B\times[0,1]$ give homotopies on the entire base. We can apply
this construction to a universal structure on a CW model. Whenever
a based homotopy is needed below, we use the simple connectivity
of the target.

\newpage
\begin{lemma}\label{lem:move}
After shrinking the chart domains, there is a continuous function
$\varepsilon:B\to(0,\infty)$ and there are local parametrizations
$E_i(b,y)$ for $|y|\le\varepsilon(b)$, continuous with all derivatives
in $y$, such that
\[
 E_i(b,0)=x_i(b),\qquad D_yE_i(b,0)=M_i(b),\qquad
 E_j(b,y)=g_{ji}\big(E_i(b,y)\big).
\]
The transitions at the new points are locally represented by fixed
diffeomorphisms, and obey the cocycle identities there.
\end{lemma}

\begin{proof}
Choose locally finite weights $w_i$ with closed supports $K_i$
inside the original charts. Use $\{w_i>0\}$ as the new domains,
with a fresh subordinate partition for the classifying map.
First choose representatives on a neighbourhood of the graph of
$x_i$ over $K_i\cap K_j$, relative to this closed intersection.
To do so take a locally finite closed refinement, with interiors
covering the intersection, of an open cover on which the germs
have fixed representatives. At any $b$ only the pieces containing
$b$ have to be retained on a sufficiently small neighbourhood of
$b$. The corresponding finitely many representatives agree on an
open ball about $x_i(b)$ by equality of germs. At nearby base points
the marked point is still in this ball, and any of the remaining
pieces gives the same map there. This constructs the required
representatives, locally independent of the base parameter. By the
same argument the identities of germs on triple intersections hold
as identities of maps on smaller neighbourhoods of the graphs.

For $v$ close to $x_i(b)$ set
\[
 B_i(b,v)=\sum_l w_l(b)M_l(b)^{-1}
                  \big(g_{li}(v)-x_l(b)\big).
\]
Only indices with $b\in K_l$ need be used. Working on closed supports
ensures continuity, with all vertical derivatives, even as a weight
drops to zero. Locally the sums involve just finitely many smooth
maps with continuous coefficients. The cocycle rule gives
\[
 B_j(b,g_{ji}(v))=B_i(b,v),\qquad
 B_i(b,x_i(b))=0,\qquad D_vB_i(b,x_i(b))=M_i(b)^{-1}.
\]
Take $E_i$ to be the inverse in the last variable near the marked
point. The inverse function theorem with the finitely many
coefficients as parameters gives the asserted continuity on smaller
balls. The first identity gives compatibility by uniqueness of
local inverses.

Near each base point a single positive bound works for all
participating charts, inverses and compositions, since the family
of closed supports is locally finite. We may impose further open
conditions on these neighbourhoods, such as the domains of the
collars below. Average half of these bounds with a second subordinate
partition of unity. At each point the largest contributing bound
works for all the charts there, so the average works too.
Throughout, the maps $E_i$ prescribe points and frames only.
\end{proof}

\subsection{A collar and the transverse product}

For small $z>0$ put
\[
        \rho=h(z)=\exp(-\exp(1/z)).
\]
We use this change of variable as in the smoothing of actions
along a boundary \cite{GParkhe}. If a transition multiplies $\rho$
by a smooth positive function $c(x,\rho)$, its new coordinate is
\begin{equation}\label{eq:gcollar}
     z'=\frac{z}{1+z\log\big(1-e^{-1/z}\log c(x,h(z))\big)} .
\end{equation}
Both $h(z)$ and $e^{-1/z}$ extend smoothly by zero with all jets
zero. Consequently $z'=z$ on the extended side. Any other component
smooth up to $\rho=0$ extends there by its boundary value as a
function of $x$. These formulas preserve composition as germs, by
conjugacy on the positive side and the boundary action on the
negative side. The same applies to inverses. At zero the germ
includes the positive side of the extension.

Let $\mu:\mathcal F_1\times\mathcal F_1\to F$ be the ordered transverse
product, acting on charts and frames by direct product, and let
$s:\mathcal F_1\to F$ adjoin a trivial coordinate first. Write $i_1,i_2$
for the axes and $\Delta$ for the diagonal.

\begin{lemma}\label{lem:diagonal}
On the whole space $\mathcal F_1$ there are homotopies
\[
                 \mu i_1\simeq\mu i_2\simeq\mu\Delta\simeq s .
\]
\end{lemma}

\begin{proof}
A trivial last coordinate can be moved to the first position
by the chart rotation $J(x,z)=(-z,x)$ followed by right multiplication
of the frame along a path from the identity to $J^{-1}$. This
accounts for both axes.

Represent a framed structure in dimension one by $x_i$, positive
scalars $m_i$ and increasing transitions $g_{ji}$. Apply
Lemma~\ref{lem:move} in dimension one. Starting at the diagonal,
move to the marked pair and frame
\[
    \big(x_i(b),E_i(b,r)\big),\qquad
    \operatorname{diag}\big(m_i(b),\partial_r E_i(b,r)\big),
        \qquad 0\le r\le\varepsilon(b).
\]
We parametrize the motion by $r/\varepsilon(b)$. The transition
associated to $g=g_{ji}$ is $g\times g$. At the positive end the
second point lies to the right of the first. Shrink the bounds
so that the separation is less than $e^{-e}$ for every
$0<r\le\varepsilon(b)$. Change charts from
$(x,y)$ to $(x,z)$ with $y-x=h(z)$. The separation $\rho=y-x$
is multiplied by
\[
             c(x,\rho)=\int_0^1 g'(x+a\rho)\,da>0.
\]
By \eqref{eq:gcollar} each fixed $g$ thus gives a fixed smooth
transition $\widehat g$ across the collar, equal to $(g(x),z)$
for $z\le0$.

Now decrease $r$ to zero. The second coordinate
$h^{-1}(E_i(b,r)-x_i(b))$ tends continuously to zero. Continue
to a common negative value. For frames on this part of the path
take the weighted average in chart $i$
\[
       \sum_l w_l(b)\,D\widehat g_{il}
                          \operatorname{diag}(m_l(b),1),
\]
where derivatives are taken at the current marked points in chart
$l$. The chain rule gives compatibility. The differentials and
the frames in this sum are lower triangular with positive diagonal.
So is the initial product frame after the chart change, and one
can interpolate linearly from it to the average. On the negative
side the frame is exactly $\operatorname{diag}(m_i,1)$.

The representatives on closed supports from Lemma~\ref{lem:move}
give continuous germs also at the crossing, since on a neighbourhood
of each parameter we use the same extended local diffeomorphism.
At the positive chart change one may keep the motion constant on
a short time interval and use both charts there. On $z>0$ the
extended transitions agree exactly with the product transitions
under the fixed chart change, which gives the cross transitions
for this interval. This yields a framed cocycle on the cylinder.
The endpoint has the trivial coordinate last, and the initial
rotation argument identifies this axis with $s$. Taking the
universal structure proves the lemma.
\end{proof}

\subsection{From fixed germs to two actions on the sphere}

For $M\in\GL_n^+(\RR)$ write $p_M(u)=Mu/|Mu|$ on the sphere of
positive rays, oriented by the outward normal first. On $X$ the
circle action defines a map $\psi:X\to\mathcal F_1$ by using the
marked point and positive tangent
\[
             u_M=p_M(e_1),\qquad
             T_M=D_{e_1}p_M(e_2)
                =\frac{(I-u_Mu_M^{\mathsf T})Me_2}{|Me_1|}.
\]
For a transition $A$ these data are carried to those for $AM$ by
$p_A$ and its derivative. Similarly let $\Phi:X_3(\RR)\to F$ be the
evaluation on $S^2$ at a transported framed point. The initial
positively framed point can be chosen freely on either sphere, since
a path of such points induces a homotopy of evaluations.

Write $\widehat M=(\det M)^{-1/2}M$ in rank two. The homomorphism
of the discrete isotropy group $g\mapsto\widehat{D_0g}$, together
with $M\mapsto\widehat M$ on frames, induces $d:\mathcal X_2\to X$.
Here we use the model of $\mathcal X_2$ as the homotopy quotient
of $\GL_2^+(\RR)$ under the derivative action of the isotropy
group. Normalization commutes with multiplication.

\begin{lemma}\label{lem:linear}
One has $j_2\simeq s\psi d$ and $f\simeq s\psi$. In particular
$j_2\simeq f d$.
\end{lemma}

\begin{proof}
Take the universal fixed-point cocycle with marked points zero.
For a fixed germ representative $g$ with $A=D_0g$, write
\[
      g(\rho u)=\rho b_g(u,\rho),\qquad
      b_g(u,\rho)=\int_0^1 (D_{a\rho u}g)u\,da .
\]
The function $b_g$ is smooth with $b_g(u,0)=Au$. Write
$C(v)=(h^{-1}(|v|),v/|v|)$ for the positive polar chart. By
\eqref{eq:gcollar} with $c=|b_g|$, the transition in this chart
extends to $(z,p_A(u))$ for $z\le0$, since its angular component
is $b_g/|b_g|$ on the positive side.

Apply Lemma~\ref{lem:move} at the origin, with the given frames
$M_i$. Move radially in the common parameter to
$v_i=E_i(b,r e_1)$ with frame $P_i=D_y E_i(b,r e_1)$ as $r$
increases from zero to $\varepsilon(b)$. Choose the bounds there
so that $r,|v_i|< e^{-e}$ and all polar charts apply for $r>0$.
Change charts by $C$ at the positive end and interpolate by positive
column rescalings to the frame
\[
       (D_{v_i}C)P_i\operatorname{diag}\big(r\lambda(r),r\big),
          \qquad \lambda(r)=\log(1/r)(\log\log(1/r))^2 .
\]
The rescaling is on the right by the same matrix in all charts,
so it preserves compatibility. Use this frame as $r$ decreases
to zero. The estimates
$v_i=rM_i e_1+O(r^2)$ and $P_i=M_i+O(r)$ are locally uniform.
For $\rho=|v_i|$, inversion gives $z=1/\log\log(1/\rho)$.
Differentiating gives $dz/d\rho=1/(\rho \lambda(\rho))$, while
$\rho/r\to|M_i e_1|$ and $\lambda(r)/\lambda(\rho)\to1$. The radial entries
therefore tend to $1$ and $0$, respectively. The projection of
$P_i e_1$ perpendicular to $v_i$ is $O(r)$, so the angular part
of the first column is $O(r\lambda(r))$. The angular part of the second
column tends to $T_{M_i}$. Thus the limiting point is $(0,u_{M_i})$
and the limiting frame consists of the unit radial vector and
$T_{M_i}$.

Proceed to negative $z$ with this same frame. The germ is now
the product of a trivial direction and the circle action of the
derivative. Positive scalar normalization changes neither the
projective action nor the transported tangent. This proves the
assertion for $j_2$. Restriction to determinant-one linear germs
with their tautological frames gives the assertion for $f$.
\end{proof}

For each subfield $L\subseteq\RR$, the representations
\[
     \rho_0(g)=\operatorname{diag}(g,1),\qquad
     \rho_2(g)=\operatorname{Sym}^2(g)
\]
induce $A_0,A_2:X_2(L)\to X_3(L)$ by application to transition
matrices and real frame matrices. We suppress the inclusions
into the real spaces when restricting $f,\psi,\Phi$.

\begin{proposition}\label{prop:actions}
There are framed homotopies $\Phi A_0\simeq f\simeq\Phi A_2$.
\end{proposition}

\begin{proof}
For the block representation start at the north pole with the frame
$(e_1,e_2)$. The chart $v\mapsto(v_1/v_3,v_2/v_3)$ identifies the
evaluation with the framed linear action at zero.

Use the ordered basis $(a,b,c)=(e_1^2,e_1e_2,e_2^2)$ for the
symmetric square. The equivariant map
\[
               S^1\times S^1\longrightarrow S^2,\qquad
                (u,v)\longmapsto uv/|uv|
\]
is an orientation-preserving local diffeomorphism at $(e_2,e_1)$.
Indeed the radial and two positive tangent columns there are
$(b,-a,c)$. By equivariance the same chart comparison works at
all transported pairs. With the image tangent frame, $\Phi A_2$
is therefore the transverse product evaluation at these two
reference points. In the product of circles move the first
reference point with its tangent to the second. This gives
$\mu\Delta\psi$ without taking any inverse of the tensor map at
a repeated point. Lemmas~\ref{lem:diagonal} and~\ref{lem:linear}
identify the result with $f$.
\end{proof}

\subsection{Rotations and specialization}

The space $X$ also models the classifying space of the discrete
universal covering group of $\SL_2(\RR)$. Indeed the action groupoid
of the discrete group on its Lie group lifts to the action groupoid
of the discrete covering group on its contractible universal cover.
The kernel acts freely by deck transformations, so quotienting by
it preserves the homotopy quotient. Let
$i:B(\RR^\delta)\to X$ be induced by the lifted rotations, with
angle measured in radians.

\begin{lemma}\label{lem:rot}
The composite $\psi i$ is null-homotopic.
\end{lemma}

\begin{proof}
On the homotopy quotient of the covering line by discrete
translations, the evaluation is the line coordinate with its unit
tangent and transitions $y\mapsto y+a$. Indeed the covering
$y\mapsto(\cos y,\sin y)$ is an equivariant local diffeomorphism
to the rotation circle. This model of the homotopy quotient maps
to $X$ by the inclusion of the lifted rotations.

Choose a smooth vector field $v(x)\partial_x$ on $\RR$ with $v>0$
on $(-1,1)$ and zero outside, and write $\phi_a$ for its flow.
The diffeomorphism $y\mapsto\phi_y(0)$ conjugates translations
to this flow on the interval. In the new charts move the marked
points to $\phi_{y+t}(0)$ as $t$ runs from zero to infinity,
using the parameter $t/(1+t)$. They extend
continuously to $1$ since $y$ stays bounded locally. Use the
fixed transitions $\phi_a$ throughout. Continue the points to $2$.
The initial transported frames are positive. A continuous choice
of positive frames on this whole path is obtained by averaging
the transported local unit vectors with a partition of unity,
interpolating to this choice at the start. At $2$ the germs and
the frames are trivial.
\end{proof}

\begin{lemma}\label{lem:path}
For each finite CW complex $T$ and $b:T\to X$ there are a number
field $L\subset\RR$ and $b_L:T\to X_2(L)$ such that
$f b\simeq f b_L$ in $F$.
\end{lemma}

\begin{proof}
Work on a connected component. The data are a representation of
$\pi_1 T$ in $\SL_2(\RR)$ and a continuous determinant-one
framing of the associated plane bundle. Fix a finite presentation.
The entries of the generator matrices generate a field
$\QQ(t_1,\ldots,t_e)(\theta)$ with the $t_i$ algebraically
independent and $\theta$ separable over $\QQ(t_1,\ldots,t_e)$.
If $e=0$ the data already suffice. Otherwise, after clearing
denominators in the minimal polynomial, the implicit function
theorem gives a smooth real branch for $\theta$ near $t=(t_i)$.
The matrix entries are rational expressions on this branch.
The determinant and relator equations hold on a neighbourhood,
since after clearing denominators they are polynomial identities
modulo the minimal polynomial over $\QQ(t_1,\ldots,t_e)$.
In detail, polynomial division for each equation gives a
multiple of the minimal polynomial with coefficients rational
in the parameters. Clear also the denominators of this quotient.
All these finitely many denominators and the leading coefficient
are nonzero at $t$ by algebraic independence, so we can avoid
their zero sets simultaneously. Join $t$ to a nearby rational vector by a segment.
At the other endpoint the entries are algebraic. Reparametrize
this smooth path of representations to obtain $\sigma_a$ constant
near $a=0,1$ and extend it by constants to $\RR$.

The corresponding plane bundle over $T\times[0,1]$ admits a
continuous framing extending the given one, by homotopy invariance
of bundles. Normalize its determinant. To obtain a homotopy of
germ structures use the action of $\pi_1T$ on $\RR\times S^1$
given by
\[
           \gamma:(a,u)\longmapsto
                      \big(a,p_{\sigma_a(\gamma)}(u)\big).
\]
Here each $\gamma$ specifies one fixed smooth diffeomorphism.
In the flat charts at parameter $a$, with local frame $M$, mark
$(a,u_M)$ and use $(0,T_M)$ as the second vector. The first
vector must project to $1$ on the first factor. These choices
form an affine bundle since all transitions preserve that
coordinate. A partition of unity gives a section agreeing with
the constant parameter vector on smaller end collars, where the
representations are constant. The marked points need only be
continuous, since we are constructing a Haefliger cocycle.
We obtain a framed concordance
between the stabilized circle evaluations. Lemma~\ref{lem:linear}
identifies its ends with the desired maps. Take the compositum
of the finitely many fields for the different components.
\end{proof}

\section{The two representations over a number field}\label{sec:arith}

We work at a fixed matrix size and use the full group of points
over a number field. This gives a comparison in all degrees.
The frame at the chosen real place contributes a degree-three
class of its own. We will keep track of this class by using
the same invariant form in both ranks.

Let $L\subset\RR$ be a number field with $r$ real places and $s$
pairs of complex embeddings. Number the real places from $0$,
starting with the given inclusion, so $r\ge1$. In this section put
\[
 \Lambda_n=\SL_n(L),\quad G_n=\SL_n(\RR),\quad
 B_n=B_n(L),\quad X_L=X_2(L),\quad C_L=X_3(L).
\]
The maps $A_0,A_2:X_L\to C_L$ are defined over $L$ in the
standard bases. Write $\rho_0,\rho_2$ for the underlying group
homomorphisms and also for the induced maps on classifying spaces.

\begin{proposition}\label{prop:rationalframe}
The algebra $H^*(C_L;\QQ)$ is exterior on $s+1$ generators of
degree three and $r+s$ generators of degree five. Both $A_i^*$
vanish on $H^5(C_L;\QQ)$. On $H^3(C_L;\QQ)$ one has
\[
                       A_2^*=4 A_0^* .
\]
Moreover, $A_0^*$ is injective on the entire subalgebra generated
by $H^3(C_L;\QQ)$.
\end{proposition}

\begin{proof}
We first use real coefficients. For $n=2,3$, the algebraic
group $\SL_n$ is connected, simply connected, absolutely almost
simple and of positive $L$-rank. By Borel and Yang
\cite[Theorem~2.1]{RBY}, restriction gives an isomorphism
\[
 H^*_{\mathrm{ct}}\left(\prod_{v\mid\infty}\SL_n(L_v);\RR\right)
                 \xrightarrow{\ \cong\ } H^*(B_n;\RR).
\]
This is the map $\mu$ of \cite[p.~691, (1)]{RBY}. It forgets
continuity and restricts cochains to the diagonal copy of the
discrete group. It is an all-degree comparison for the group
of field points. No stable range or integral lattice is involved. In particular it preserves products and
commutes with both homomorphisms.

\paragraph{Classes from the base.}
The compact duals at a real and a complex place are respectively
$\SU(n)/\SO(n)$ and $\SU(n)$. Using \cite[\S4.1]{RBY} we get
\begin{align*}
 H^*(B_2;\RR)&=
 \RR[e_0,\ldots,e_{r-1}]/(e_0^2,\ldots,e_{r-1}^2)
           \otimes \Lambda(\nu_1,\ldots,\nu_s),\\
 H^*(B_3;\RR)&=
 \Lambda(\xi_1,\ldots,\xi_s,\omega_1,\ldots,\omega_{r+s}).
\end{align*}
The degrees are $|e_i|=2$, $|\nu_i|=|\xi_i|=3$ and
$|\omega_i|=5$. The notation $\Lambda(-)$ denotes an exterior
algebra. Choose each generator from a single place, with $\xi_j$
and $\nu_j$ belonging to the same complex place. At the real
place $0$ we take $e_0$ to come from an invariant area form on
$G_2/\SO(2)$.

Each $\omega_i$ pulls back to zero under both representations,
since it comes from a single place and the corresponding
source dual there is $S^2$ or $S^3$. In particular no mixed
product of a real and a complex place enters this pullback.
At a complex place a degree-three generator on $\SU(3)$ is
represented by the Cartan form with value
$\tr(U[V,W])$ at the identity. Its restriction to the block
$\SU(2)$ is a volume form. The trace pairings induced on
$\mathfrak{su}(2)$ by the two representations are proportional
by simplicity. On $\operatorname{diag}(\mathrm i,-\mathrm i)$
the traces of the squares are $-2$ and $-8$, respectively. Thus we
can take $\nu_j=\rho_0^*\xi_j$, and then $\rho_2^*\xi_j=4\nu_j$.
For this use of naturality of compact duality
\cite[\S2.1]{RHO}, give the symmetric tensors the induced
Hermitian metric. Equivalently one may conjugate the representation
locally to respect the Cartan involutions. Inner conjugation
acts trivially on continuous cohomology.

\paragraph{A class on frames.}
The projection $p_n:X_n(L)\to B_n$ can be viewed as an
$\SO(n)$-bundle by replacing the base with the equivalent space
\[
                 B_n'=E\Lambda_n\times_{\Lambda_n}
                                       (G_n/\SO(n)).
\]
On $G_n$ let $\chi_n$ be the left invariant three-form with value
$\chi_n(U,V,W)=\tr(U[V,W])$ at the identity. It is bi-invariant
and closed by invariance of the trace pairing and the Jacobi
identity. It defines a class $u_n\in H^3(X_n(L);\RR)$.

For clarity, a closed $\Lambda_n$-invariant form on a smooth
$\Lambda_n$-space $M$ defines a class on its homotopy quotient
even when the action on $M$ is not proper. Integrate the form
on smooth singular chains of $M$. The resulting invariant
cocycle gives a cocycle on
\[
 C_*(E\Lambda_n)\otimes_{\ZZ[\Lambda_n]} C_*^{\mathrm{sm}}(M)
\]
by augmentation in the first variable. This complex computes the
homology of the homotopy quotient by the Eilenberg--Zilber theorem
and smooth approximation. In particular the construction is
natural for equivariant smooth maps. On a smooth manifold with a
principal $\Lambda_n$-bundle and an equivariant map from its
total space to $M$, the pullback class is represented by the
descended form. Indeed one can lift each smooth simplex to the
bundle and integrate there, independently of the lift.

With these choices we have the exact identities
\[
                     A_0^*u_3=u_2,\qquad A_2^*u_3=4u_2 .
\]
They hold already on the Lie groups by the trace calculation,
or its complexification followed by restriction to the split
real form. This fixes the possible ambiguity of adding a class
from the base to a class on frames.

In rank three $\chi_3$ restricts to a nonzero invariant volume
form on $\SO(3)$. Thus $1,u_3$ restrict to a cohomology basis
of the fibre. Leray--Hirsch and graded commutativity give
\[
                 H^*(C_L;\RR)=p_3^*H^*(B_3;\RR)
                                      \otimes\Lambda(u_3).
\]
In rank two we claim that integration over the circle gives
\begin{equation}\label{eq:rcartan}
                       (p_2)_!u_2=c\,e_0,\qquad c\ne0 .
\end{equation}
Indeed the ordinary fibre integral of $\chi_2$ on
$G_2\to G_2/\SO(2)$ is an invariant area form. With vertical
generator $J$ and horizontal vectors $H,S$ given by
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 H=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
one has $\tr(J[H,S])=4$, and right invariance makes the
integrand constant along the circle on translated vectors.

To identify its class on $B_2'$, the invariant area form
represents the restriction of the continuous class at place $0$
by the geometric van Est map \cite[\S2.1]{RHO}.
Indeed one can lift the bar simplices to $B_2'$ using the
straight simplices in the hyperbolic plane with vertices
$g_0o,\ldots,g_po$ for a fixed origin $o$. Integrating the
form on these simplices gives precisely the restriction
cocycle. To check the Gysin identity there, test it on maps of
closed oriented surfaces to $B_2$, which span second homology.
On each surface choose a smooth section of the associated bundle
with contractible fibre $G_2/\SO(2)$. This lifts the map to
$B_2'$ and gives a reduction to a smooth principal circle bundle.
In local flat charts the two forms are the pullbacks of the
forms on $G_2$ and $G_2/\SO(2)$ described above. Their fibre
integral identity on the surface proves \eqref{eq:rcartan} by
naturality. Here the surface test is sufficient because any
integral two-cycle can be realized by gluing oriented triangles
along paired edges and separating the links of the vertices.

\paragraph{Independence of the products.}
Put $\mathcal D=\Lambda(\nu_1,\ldots,\nu_s)\subset H^*(B_2;\RR)$.
By the Gysin sequence, $\ker p_2^*$ is the ideal generated
by the Euler class of the circle bundle. This ideal is contained
in $(e_0,\ldots,e_{r-1})$, since these classes span $H^2(B_2;\RR)$.
Thus $p_2^*$ is injective on $\mathcal D$. Moreover, for $b\in \mathcal D$,
\[
                   (p_2)_!(u_2\,p_2^*b)=c\,e_0 b
\]
with the fibre-first convention. Multiplication by $e_0$ is
injective on $\mathcal D$, and $(p_2)_!p_2^*=0$. It follows that the
classes $u_2,p_2^*\nu_1,\ldots,p_2^*\nu_s$ generate a free
exterior algebra. This proves all the assertions over $\RR$.

Finally, the displayed algebras of the bases have finite
dimension in each degree, and the same holds for the frame spaces
by the bundle spectral sequences. By universal coefficients their
rational homology is degreewise finite dimensional. Extension
of scalars from $\QQ$ to $\RR$ therefore computes cohomology in
these cases. It detects the isomorphism from the exterior algebra
on degrees three and five in rank three, the asserted equalities
of pullbacks and the injectivity on products. No individual
Cartan form needs to be rational.
\end{proof}

\section{Rational null-homotopy on the whole source}\label{sec:ratglobal}

We first give the passage from finite tests to an arbitrary CW
complex. The homotopy groups of the target may have infinite
rational dimension.

\begin{lemma}\label{lem:phantom}
Let $Y$ be a simply connected rational space and let
$V_j=\pi_jY$. In the Postnikov tower
\[
            P_jY\longrightarrow P_{j-1}Y
                      \xrightarrow{k_j}K(V_j,j+1)
\]
the map $\Omega k_j$ is null-homotopic. For any CW complex
$T$ the fibre inclusion induces an injection
\[
                 H^j(T;V_j)\longrightarrow [T,P_jY]
\]
onto the classes that are null at the preceding stage.
A map $T\to Y$ is null if it is null at all stages, or if its
restriction to each finite subcomplex is null.
\end{lemma}

\begin{proof}
Inductively $\Omega P_{j-1}Y$ is homotopy equivalent as a space to
$\prod_{2\le a<j}K(V_a,a-1)$, starting with a point at $j=2$.
Its rational homology coalgebra is graded symmetric on the
Hurewicz generators, with exterior factors in odd degrees.
For finite dimensional vector spaces this follows by dualizing
the cohomology calculation for $K(\QQ,n)$
\cite[Lemma~8.9]{RHol}. For arbitrary vector spaces take the
filtered union over finite dimensional subspaces in a simplicial
abelian group model. Homology and its diagonal commute with this
union.

We need generation by the Hurewicz classes for the actual loop
multiplication. The equivalence of spaces above need not preserve
this multiplication. Grade the coalgebra by word length in the
indicated generators. On the part of length $l$, the iterated
reduced diagonal into $l$ factors is the signed symmetrization into the tensor
power of the primitives, hence injective in characteristic zero.
It vanishes on shorter words. A Pontryagin product of $l$
primitive generators has the same $l$-fold reduced diagonal as
their graded symmetric monomial, by multiplicativity of the
diagonal. All its higher reduced diagonals vanish. Thus it has
length at most $l$, as is seen by testing the longest nonzero
component. Subtraction of such products reduces the length and
proves the generation assertion.

Now $\Omega k_j$ preserves the Pontryagin product, and its target
$K(V_j,j)$ has zero positive homology in degrees less than $j$.
All the generators have degrees less than $j$, so the induced map
on positive rational homology vanishes. Universal coefficients
give nullity of $\Omega k_j$. Its homotopy fibre is $\Omega P_jY$,
which continues the induction and gives a homotopy section of
$\Omega P_jY\to\Omega P_{j-1}Y$.

In the homotopy fibre model for $P_jY$, a map lying over a null
class at the preceding stage gives a map into $K(V_j,j)$ once a
null-homotopy has been chosen. Changing that choice translates
the class by the image of a map $T\to\Omega P_{j-1}Y$ under
$\Omega k_j$. This proves the stated injection.

If a map to $Y$ is null on finite subcomplexes, assume inductively
that it is null in $P_{j-1}Y$. Its unique class in $H^j(T;V_j)$
restricts to zero on each finite subcomplex by the injection.
Since $V_j$ is divisible, universal coefficients identify
$H^j(T;V_j)$ with $\Hom(H_j(T;\ZZ),V_j)$, and each cycle uses
a finite subcomplex. Thus the map is null
in $P_jY$ as well.

Finally, whenever all stages are null, choose the null-homotopies
compatibly. The homotopy sections above give surjections
$[T,\Omega P_jY]\to[T,\Omega P_{j-1}Y]$. One can therefore correct
the next null-homotopy by a lifted difference loop, then use
homotopy lifting relative to the two ends to make the projected
null-homotopy agree exactly with the chosen one. Taking a tower
of fibrations and using $Y\simeq\operatorname{holim}_jP_jY$
gives the required null-homotopy. The argument can be applied
componentwise.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rat}]
Write $Y=F_{\QQ}$, and keep $L$ fixed for now. Choose rational
bases of $H^3(C_L;\QQ)$ and $H^5(C_L;\QQ)$ and form their
classifying map
\[
 c:C_L\longrightarrow D_3\times D_5,\qquad
 D_3=K(\QQ,3)^{s+1},\quad D_5=K(\QQ,5)^{r+s}.
\]
Proposition~\ref{prop:rationalframe} and the cohomology of
Eilenberg--Mac\,Lane spaces show that $c$ is an isomorphism on
rational cohomology in all degrees. It is therefore a rational
homology equivalence, and induces an isomorphism on cohomology
with any rational vector space coefficients.

The composite $C_L\xrightarrow{\Phi}F\to Y$ factors up to
homotopy through $c$. Indeed, for the mapping cylinder pair
$(M_c,C_L)$, extend the given map along the Postnikov tower
of $Y$. At stage $j$ the relative obstruction belongs to
$H^{j+1}(M_c,C_L;\pi_jY)=0$. The coefficients are constant
by simple connectivity. Using a tower of fibrations, the lifts can be chosen over the
previous maps and relative to $C_L$ by the homotopy lifting
property for the mapping cylinder pair. This gives a compatible
extension to the homotopy limit. This argument
requires no nilpotence assumption on $C_L$.

Write $\Theta:D_3\times D_5\to Y$ for the resulting map and
$\theta$ for its restriction to $D_3$. Put
$g=\operatorname{pr}_3 c A_0:X_L\to D_3$. We have
\[
       c A_0\simeq(g,0),\qquad c A_2\simeq([4]g,0),
       \qquad \theta g\simeq\theta[4]g ,
\]
where $[4]$ is multiplication by four on $D_3$.
The first two assertions follow from Proposition~\ref{prop:rationalframe}
and the third from $\Phi A_0\simeq f|_{X_L}\simeq\Phi A_2$,
where restriction denotes precomposition with $X_L\to X$.
Moreover $g^*$ is injective for every rational vector space of
coefficients. Indeed injectivity over $\QQ$ on the exterior
algebra of degree-three classes says precisely that $g_*$ is
surjective on rational homology.

Suppose $\theta$ is null at stage $j-1$. Lemma~\ref{lem:phantom}
gives a unique class $a_j\in H^j(D_3;\pi_jY)$ at stage $j$.
Applying its injection also on $X_L$ gives
\[
                      g^*a_j=g^*[4]^*a_j .
\]
Hence $a_j=[4]^*a_j$. The only possible positive degrees are
$j=3l$, in which $[4]^*$ acts by $4^l$. Thus $a_j=0$. Induction
and Lemma~\ref{lem:phantom} give $\theta\simeq *$, so
$f|_{X_L}$ is rationally null.

By Lemma~\ref{lem:path}, the composite $X\xrightarrow f F\to Y$
is now null on each finite subcomplex, since the corresponding
test can be taken over a number field. Lemma~\ref{lem:phantom}
gives nullity on all of $X$. Composing with $d$ and using
$j_2\simeq f d$ proves the theorem.
\end{proof}

\section{The first integral stages}\label{sec:int}

We now keep integral coefficients. Write $Y\langle j\rangle$ for the
$j$-connected cover of a simply connected space $Y$, and $\tau_{\le n}$
for truncation of a spectrum. Suspension spectra are reduced. We use
based maps throughout. The targets of the geometric homotopies are
simply connected, so the required based homotopies exist.

\subsection{Lifting both axes}

\begin{lemma}\label{lem:axes}
Let $A$ be $2$-connected and $Y$ be $3$-connected. Suppose
$m:A\times A\to Y$ has both axis restrictions and its diagonal
restriction homotopic to $s:A\to Y$. There is a lift of $m$ to
$Y\langle5\rangle$ with the same property for a lift $s_5$ of $s$.
In particular $P_5s$ is null. There is a stable factorization
\[
  \Sigma^\infty A\xrightarrow{\ \overline\Delta\ }
  \Sigma^\infty(A\wedge A)\longrightarrow
  \Sigma^\infty Y\langle5\rangle
\]
of $\Sigma^\infty s_5$, where the first arrow is the reduced diagonal.
\end{lemma}

\begin{proof}
Start with $m_3=m$ and carry out the following step for $j=4,5$.
The next cover is the homotopy fibre of
$Y\langle j-1\rangle\to K(\pi_jY,j)$ inducing the identity in degree
$j$. Write $c$ for its pullback by $m_{j-1}$. Since $A\wedge A$ is
$5$-connected,
\[
        c=p_1^*c_1+p_2^*c_2
\]
with $p_i$ the projections. Inductively the three restrictions are homotopic already in
$Y\langle j-1\rangle$. They give
$c_1=c_2=c_1+c_2$. Thus $c=0$.

Choose a lift. For each axis transport the restricted lift along
a chosen homotopy from the axis to the diagonal in the preceding
cover. Subtract this transported lift from the diagonal lift.
The differences $d_1,d_2$ belong to $H^{j-1}(A;\pi_jY)$, by the
description of a lift as a null-homotopy. Changing the lift by
$p_1^*a+p_2^*b$ changes the differences to $d_1+b,d_2+a$.
Indeed the change on the diagonal is $a+b$, whereas it is $a$ on
the first axis and $b$ on the second. Taking $a=-d_2$ and $b=-d_1$
completes the step.

In the stable splitting of the product, the diagonal restriction of
the final lift is the sum of its two axis restrictions and its
smash component composed with $\overline\Delta$. Subtract the two
copies of $\Sigma^\infty s_5$ to obtain the stated factorization,
with the negative of the smash component as second arrow.
\end{proof}

Apply Lemma~\ref{lem:axes} with $A=\mathcal F_1$, $Y=F$ and
$m=\mu$, using Lemma~\ref{lem:diagonal} and classical connectivity.
This proves the assertion about $P_5s$ and, by the geometric
reduction, that about $P_5j_2$. The use of a cover is important.
We have imposed no vanishing condition on $\pi_4F$.

\subsection{A quotient of the third homology of the real frame space}

Write $B=B_2(\RR)$ and $p:X\to B$ for the frame bundle. We use its
oriented circle reduction, with Euler class $e$ and homology transfer
$\tau$. Let $i:B(\RR^\delta)\to X$ denote the lifted rotations of
Lemma~\ref{lem:rot}. Set
\[
 D=\ker(e:H_2(B;\ZZ)\to\ZZ),\qquad
 V=H_3(X;\ZZ)/\tau(D).
\]
In particular we do not require injectivity of $\tau$ on $D$. For
the issue with deducing that injectivity from rational vanishing of
$e^2$, see \cite[p.~191, (2.40)]{PS} and
\cite[Remark~6.5 and the appendix to \S6]{KMM}.

\begin{lemma}\label{lem:quotient}
$H_1(X;\ZZ)=0$, and $H_2(i;\ZZ)$ is a split surjection onto
$H_2(X;\ZZ)\cong D$. Both $D$ and $V$ are rational vector spaces.
Moreover $\psi_*:H_3(X;\ZZ)\to H_3(\mathcal F_1;\ZZ)$ factors through $V$.
\end{lemma}

\begin{proof}
All unmarked homology groups have integral coefficients.
The group $\SL_2(\RR)$ is perfect. The second homology calculation
of Sah and Wagoner and the rotation result of Tsuboi
\cite{SW,TsuCircle}, in the form recorded in
\cite[Remark~6.5 and the paragraph following it]{KMM}, give
\[
 H_2(B)=\ZZ\oplus K_2^0(\RR),\qquad
 D=K_2^0(\RR)=\im\big(H_2(B\SO(2)^\delta)\to H_2(B)\big).
\]
Here the Euler number is an isomorphism on the first summand
and $K_2^0$ omits the sign summand of order two in $K_2$.
For the unit Euler number one may also lift genus-two Fuchsian
holonomy through the double cover of the projective group.
The Euler number of the boundary action has absolute value two
and is twice that of the lifted plane.

For clarity, recall why the required divisibility holds.
For every real quadratically closed field $R$, the natural map
\[
 H_3(\SL_2(R)^\delta;\ZZ)\longrightarrow K_3^{\mathrm{ind}}(R)
\]
is an isomorphism by \cite[Theorem~6.1]{CC} (see also \cite{Sah}).
This includes $\RR$, where every positive element is a square.
Thus $\mathcal B_3=H_3(B)\cong K_3^{\mathrm{ind}}(\RR)$.
This comparison for the base group uses no assertion about
the kernel of $\tau$ for its covering group.
For any prime $\ell$ the Merkurjev--Suslin sequence
\cite{MS}, in the form of \cite[Theorem~3.1]{FM}, gives
\[
 \mathcal B_3[\ell]\cong H^0(\RR,\mu_\ell^{\otimes2})=\ZZ/\ell,
 \qquad 0\to \mathcal B_3/\ell \mathcal B_3\to H^1(\RR,\mu_\ell^{\otimes2})
               \to K_2(\RR)[\ell]\to0 .
\]
The absolute Galois group has order two and the twist is
trivial. The middle term in the short sequence vanishes for
odd $\ell$ and has order two for $\ell=2$.
The symbol $\{-1,-1\}$ has order two by bilinearity and the
sign pairing. Thus the right-hand arrow is an isomorphism in
all cases and $\mathcal B_3$ is divisible. The only possible
nonzero element of prime order in $K_2(\RR)$ is the indicated
sign symbol, which lies outside $K_2^0(\RR)$. Consequently
$D[\ell]=0$ for every prime $\ell$. Any nonzero torsion
element would have a multiple of prime order, so $D$ is
torsion-free.
The group $D$ is divisible as the image of the exterior square
of the divisible rotation group. This proves the assertion about $D$.

Gysin exactness now gives $H_1(X)=0$ and $H_2(X)\cong D$.
The epimorphism from the additive reals to the rotations
is surjective on second homology by the exterior square formula.
Thus $H_2(i)$ is onto, and it splits since both groups are rational
vector spaces. Pulling the circle bundle back to $B\SO(2)^\delta$
gives a total space homotopy equivalent to $B(\RR^\delta)$. More explicitly, the pullback bundle is
$E\SO(2)^\delta\times_{\SO(2)^\delta}\SO(2)$, using the
rotation reduction. Replacing the last circle by its covering
line and the acting group by its discrete cover identifies its
map into $X$ with $i$. The Gysin maps are natural for this
pullback, so transfer of a rotation class maps to the transfer
of its image. Hence $\tau(D)\subseteq\im H_3(i)$. Lemma~\ref{lem:rot} gives the last
claim.

It remains to check $V$. The square $e^2$ is the first Pontryagin
class of the flat plane and is zero over $\RR$. Hence
$e\cap H_4(B)\subseteq D$ by pairing once more with $e$.
The integral Gysin sequence modulo $\tau(D)$ gives an exact sequence
\begin{equation}\label{eq:realV}
                  0\to\ZZ\to V\to \mathcal B_3\to0 .
\end{equation}
For each prime $\ell$, universal coefficients give
$H_3(B;\mathbb F_\ell)=0$ and
$H_2(B;\mathbb F_\ell)=\mathbb F_\ell$.
The restriction of $e$ to rotations of order $\ell$ generates
their second integral cohomology, and its square remains nonzero
modulo $\ell$. Indeed the reduction of the degree-two generator
has all powers nonzero, also for $\ell=2$ when it is the square
of the degree-one generator. A four-cycle pairing nontrivially
with $e^2$ therefore caps to a class pairing nontrivially with
$e$. As the target has dimension one, capping with $e$ maps
$H_4(B;\mathbb F_\ell)$ onto $H_2(B;\mathbb F_\ell)$.
The mod-$\ell$ Gysin sequence yields $H_3(X;\mathbb F_\ell)=0$,
so $V/\ell V=0$. The connecting homomorphism
$\mathcal B_3[\ell]\to\ZZ/\ell$ in \eqref{eq:realV} is therefore surjective
and hence bijective. Consequently $V[\ell]=0$ for every prime.
\end{proof}

\subsection{A rational spectrum in an integral factorization}

Put $A=\mathcal F_1$, $P=H_3(A;\ZZ)$ and let
$\ell:V\to P$ be the factor from Lemma~\ref{lem:quotient}.
Write $u\in H^3(X;V)$ for the class of the quotient map and
$\iota\in H^3(A;P)$ for the class of the identity. These classes
are unique since $V$ is injective and $A$ is $2$-connected.

\begin{lemma}\label{lem:pullback}
The map $\psi$ lifts to the homotopy pullback
\[
       Z=A\times^h_{K(P,3)}K(V,3)
\]
formed with $\iota$ and $K(\ell,3)$. The space $Z$ is
$2$-connected and $H_3(Z;\ZZ)=V$.
\end{lemma}

\begin{proof}
The difference $\psi^*\iota-\ell_*u$ lies in
$\operatorname{Ext}^1_{\ZZ}(H_2(X;\ZZ),P)$.
Its pullback along $i$ is zero. Indeed $\psi i$ is null,
and $i^*u$ has a representative with coefficients in the
image of $H_3(B(\RR^\delta);\ZZ)\to V$. This image is a rational
subspace, since the source is the third exterior power of the
additive reals, by passage to finitely generated subgroups.
The representative exists by universal coefficients and pushes
forward to $i^*u$ by uniqueness. Its coefficients are killed by
$\ell$. Since $H_2(i)$ is split surjective, pullback on the
extension group is injective. The two classes on $X$ are equal.
This gives the lift. The assertions on $Z$ follow from the
homotopy sequence and Hurewicz, since $\iota$ induces an
isomorphism on $\pi_3$.
\end{proof}

Write $E=F\langle5\rangle$ and choose $s_5$ by
Lemma~\ref{lem:axes}. Fix the lift $\widetilde f=s_5\psi$ of $f$
up to homotopy and use $\widetilde j=\widetilde f d$ for $j_2$.
By naturality of the reduced diagonal the stable map of
$\widetilde f$ factors through $\Sigma^\infty(Z\wedge Z)$.
Define
\[
 U=\tau_{\le7}\Sigma^\infty(Z\wedge Z),\qquad
 W=\tau_{\le7}\Sigma^\infty E.
\]
We obtain stable maps
\begin{equation}\label{eq:factor}
       \Sigma^\infty X\xrightarrow{\,q\,} U
                       \xrightarrow{\,\alpha\,} W .
\end{equation}
Here $q$ uses the chosen lift $X\to Z$ followed by the reduced
diagonal and truncation. Freudenthal identifies
$P_7 E\simeq\Omega^\infty W$. Thus \eqref{eq:factor} represents
the actual seventh stage of the lift.

The spectrum $U$ is rational. Indeed $Z\wedge Z$ is $5$-connected
and its integral homology in degrees six and seven is
\[
        V_6=V\otimes V,\qquad
        V_7=(V\otimes H_4(Z;\ZZ))\oplus(H_4(Z;\ZZ)\otimes V).
\]
All tensors are over $\ZZ$. The Tor term vanishes since $V$
is flat. Both groups are rational vector spaces. They agree with
the homotopy groups of $U$ in these degrees. To see this, smash the
fibre of the sphere unit to $H\ZZ$ with $\Sigma^\infty(Z\wedge Z)$.
The smash starts in degree seven, and its bottom group is
$(\ZZ/2)\otimes V_6=0$. This proves the assertion. In particular
\[
                 U\simeq \Sigma^6 HV_6\vee\Sigma^7 HV_7 .
\]
One can obtain the projections by using universal coefficients
to represent the identity in each homology group, since both are
injective. They give an isomorphism on homotopy groups.

\subsection{The coefficients seen by the lift}

Write $q_i$ for the two components of $q$ in this splitting,
$\alpha_i:V_i\to\pi_i E$ for the map on homotopy groups, and
\[
             J_i=\im\big(H_i(X;\QQ)\xrightarrow{q_i}V_i\big),
             \qquad i=6,7 .
\]
The arrow in this definition evaluates a class with coefficients
in $V_i$.

\begin{lemma}\label{lem:torsion}
Both $\alpha_i(J_i)$ are divisible torsion groups. The first
class of $\widetilde f$ in $H^6(X;\pi_6F)$ comes from
$H^6(X;\alpha_6(J_6))$.
\end{lemma}

\begin{proof}
The lift $\widetilde f$ becomes null after rationalization.
Indeed, rationalizing $E\to F\to P_5F$ identifies the first term
with the homotopy fibre of the other two, by the homotopy
sequences. By Theorem~\ref{th:rat}, the rationalized lift lies
in the image of the boundary from $\Omega P_5(F_{\QQ})$.
This boundary is null. The loop projections in the proof of
Lemma~\ref{lem:phantom} have homotopy sections. Iterating them
from the fifth stage and using fibration models to obtain a
compatible family gives a section up to homotopy of
$\Omega F_{\QQ}\to\Omega P_5(F_{\QQ})$.

After rationalization a map between the spectra in
\eqref{eq:factor} is detected on rational homology, and the
rational stable Hurewicz maps are isomorphisms. In particular
the composite on $H_i(X;\QQ)$ is $\alpha_i$ on $J_i$ followed
by rationalization. It vanishes by the preceding paragraph.
The image of $J_i$ is therefore torsion, and divisible since
$J_i$ is a rational vector space.

Projection of $W$ to its sixth stage induces on $U$ precisely
the map represented by $\alpha_6$ on the first summand.
The class $q_6$ comes from $H^6(X;J_6)$ by universal coefficients,
since $J_6$ and $V_6$ are injective. Pushing this representative
forward proves the claim, including the potential extension term
in cohomology with coefficients in $\pi_6 F$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:lift}]
Pull back along $d$. For a CW complex $T$, adjoin a disjoint
basepoint to form $T_+$. The image of $[\Sigma^\infty T_+,U]$
under $\alpha$ is a divisible subgroup of
$[\Sigma^\infty T_+,W]=[T,P_7E]$. It contains every pullback
of the indicated lift, using the map from $T_+$ to the based
source that takes the added point to the basepoint.
If $T$ is finite, the subgroup generated by all such pullbacks
is contained in the torsion part of this divisible subgroup.
Indeed rationalization of stable maps out of a finite spectrum
tensors the group of maps with $\QQ$, and the lift is rationally
null. The torsion part of a divisible group is divisible.
\end{proof}

\section{Integral homology and finite tests}\label{sec:tests}

Let $k$ be the field of real algebraic numbers and put $X_k=X_2(k)$.
We use the restriction $X_k\to X$ without assuming that
specialization preserves the chosen lift.

\begin{lemma}\label{lem:seventh}
$H_7(X_k;\QQ)=0$. In particular $q_7$ vanishes on $X_k$.
\end{lemma}

\begin{proof}
Number fields $L\subset k$ having at most two real places
are cofinal. If there is more than one real place, use weak
approximation to find an element positive at the given place
and negative at every other real place. Adjoining its positive
square root leaves exactly two real places. The homology of
$X_k$ is the filtered colimit of the homologies of $X_2(L)$.
For example, in the bar model with coefficients in singular
chains of the Lie group every finite set of group elements is
defined over one number field.

Use the real cohomology description of $B_2(L)$ from
Proposition~\ref{prop:rationalframe}. The Euler class of the
frame circle is a nonzero multiple of $e_0$. Indeed the
$\SO(2)$-connection obtained by projecting the Maurer--Cartan form
onto the skew matrices is left invariant. Its curvature on the
symmetric tangent matrices $H,S$ above is $-[H,S]\ne0$.
The bracket is already skew. The Euler form is therefore a nonzero multiple of the invariant
area form at place $0$. Pulling back to surfaces as in
\eqref{eq:rcartan} identifies its class on the base.

With at most two real places every degree-seven monomial in the
base is a multiple of $e_0$, since it must have degrees $2,2,3$.
The annihilator of $e_0$ is the ideal $(e_0)$ and has zero
degree-six part. Indeed a degree-four monomial without $e_0$
would require two other distinct real places. The Gysin sequence
gives $H^7(X_2(L);\RR)=0$. Universal coefficients and passage to
the colimit give the assertion. The last statement follows
since $V_7$ is a rational vector space.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hom}]
On $X_k$, \eqref{eq:factor} factors through $\Sigma^6 HV_6$
by Lemma~\ref{lem:seventh}. This spectrum has zero seventh
homology with coefficients in any abelian group $M$. Indeed,
its integral homology is $V_6$ in degree six and zero elsewhere
by rationality, and $V_6$ is flat. Thus both terms in the
universal coefficient sequence vanish in degree seven. The truncation $\Sigma^\infty E\to W$ preserves ordinary
homology through degree seven, by connectivity of its fibre.
Thus $f|_{X_k}$ induces zero on seventh homology with coefficients
in $M$. Every class of $H_7(X;M)$ is supported on a finite subcomplex.
Lemma~\ref{lem:path} applied to its inclusion gives zero for
$f_*$ on that class. Compose with $d$.

For any torsion coefficient group the homology of $U$ is zero
in every degree, by flatness of rational vector spaces and
vanishing of their tensor products with torsion groups. Apply
the same truncation argument directly on $X$ through degree seven.

Finally, the homology universal coefficient sequence for
$\mathcal X_2$ splits as a sequence of abelian groups, with
no natural splitting required. A complementary summand to
$H_6(\mathcal X_2;\ZZ)\otimes M$ is a Tor group, hence torsion.
Its image in $H_6(U;M)=V_6\otimes M$ is zero, since this
tensor product is a rational vector space. By \eqref{eq:factor}
and naturality on the tensor summand this proves the image
formula.
\end{proof}

\subsection{How much sixth homology suffices?}

The kernel of the integral Hurewicz map
\[
                 h:\pi_6F\longrightarrow H_6(F;\ZZ)
\]
is killed by four. Indeed $F$ is $3$-connected, so Freudenthal
identifies $\pi_6 F$ with its stable group. The kernel is an
image of $\pi_6(I\wedge\Sigma^\infty F)$, where $I$ is the fibre
of the sphere unit to $H\ZZ$. Only $\pi_1 I$ and $\pi_2 I$ can
contribute, since $\Sigma^\infty F$ starts in degree four.
The first two stable stems give $\pi_1 I=\pi_2 I=\ZZ/2$.
The terms from the two layers are $H_5(F;\ZZ/2)$ and
$H_4(F;\ZZ/2)$. Each has exponent dividing two, so the bound
follows without a splitting assumption.

Let $L_6\subset V_6$ be the image of $H_6(X_k;\ZZ)$ under $q_6$.
Denote localization of the target of a homomorphism at $p$ by
a subscript $(p)$ on the homomorphism.

\begin{lemma}\label{lem:lattice}
If $a\alpha_{6,(p)}$ kills $L_6$ for a positive integer $a$,
then $a$ kills the localized seventh stage of the chosen lift
on every finite test in $X_k$.
\end{lemma}

\begin{proof}
For $b:T\to X_k$ with $T$ finite, the image $M$ of
$H_6(T;\ZZ)$ in $L_6$ is finitely generated and free.
By universal coefficients its defining homomorphism is realized
by a class in $H^6(T;M)$. Its image with coefficients in $V_6$
is $b^*q_6$ by injectivity of $V_6$ as a coefficient group.
Since $b^*q_7=0$, the map to $U$ factors through $\Sigma^6 HM$.
The map from a wedge of six-spheres in spectra given by a basis
of $M$ to $\Sigma^6 HM$ has cofibre with zero homotopy groups
through degree seven. This follows from the isomorphism on
$\pi_6$ and the vanishing of $\pi_7$ of the target. Consequently
maps from $\Sigma^6 HM$ to $W_{(p)}$ are detected on this wedge.
The multiple $a$ of the relevant map is zero there by hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
Suppose first that $H_6(F;\ZZ)$ has no subgroup isomorphic to
the Pr\"ufer $p$-group $\ZZ[1/p]/\ZZ$. Then the $p$-part of
$\alpha_6(J_6)$ has zero image under $h$, since a nonzero
divisible $p$-primary group contains such a subgroup.
A divisible group killed by four is zero. This proves
$\alpha_{6,(p)}(J_6)=0$. Lemma~\ref{lem:torsion} gives the
sixth-stage result on the entire source. As $L_6\subset J_6$,
Lemma~\ref{lem:lattice} with $a=1$ gives the seventh-stage
result on finite algebraic tests. For any finite test of $j_2$,
apply Lemma~\ref{lem:path} after $d$ and take the projection
to $P_7(F_{(p)})$. For a complex of dimension at most seven,
maps into $F_{(p)}$ are detected at that stage.

The seventh-stage test implies the sixth-stage test. The latter
implies vanishing on sixth homology, since every integral
six-cycle is represented on a finite six-dimensional subcomplex
of a CW model using cellular chains, and $F\to P_6 F$ induces
an isomorphism on sixth homology. Localization is exact.
Conversely $X_k$ maps to $\mathcal X_2$ by linear germs with
their given frames. On $H_6(X_k;\ZZ)$ the induced map to
$H_6(F;\ZZ)$ is $h\alpha_6 q_{6*}$ by naturality of Hurewicz
and \eqref{eq:factor}. Hence vanishing on sixth homology gives
$h_{(p)}\alpha_6(L_6)=0$. For odd $p$ we can cancel $h_{(p)}$
on this image. Lemma~\ref{lem:lattice} and specialization
complete the equivalence. At $p=2$ the same argument gives
$4\alpha_{6,(2)}(L_6)=0$, so the lemma applies with $a=4$.
\end{proof}

\paragraph{What remains open.}
We do not know whether $H_6(F;\ZZ)$ contains any Pr\"ufer
subgroup. A nonzero sixth homology value of $j_2$ would
disprove integral nullity.
The factorization places such a value inside a divisible
torsion subgroup of $H_6(F;\ZZ)$. In particular reduction
modulo an integer cannot detect it. Even a zero map on sixth
homology leaves a question at the prime two, as well as the
passage from finite tests to a single integral null-homotopy.
For instance, a map from a rational vector space to a divisible
torsion group can vanish on an integral lattice and be nonzero
elsewhere, as in $\QQ\to\QQ/\ZZ$. It would be useful to determine
the actual subgroup $L_6$ and the restriction of $\alpha_6$ to it.
No conclusion about integral stages above seven is obtained here.

\end{document}